\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{RGB}{15,57,152}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,linktoc=all,
pdftitle={Hausdorff dimension of distance sets at and below the Falconer threshold},
pdfsubject={Euclidean distances determined by sets of pairs of positive product measure},
pdfkeywords={Distance sets, Hausdorff dimension, radial projections, Fourier energy}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\Sp}{\mathbb S^{d-1}}
\newcommand{\hdim}{\dim_{\mathrm H}}
\newcommand{\pdim}{\dim_{\mathrm P}}
\newcommand{\ma}{\mathcal M}
\newcommand{\pairs}{\mathcal P}
\newcommand{\calE}{\mathcal E}
\newcommand{\hc}{\mathcal H}
\newcommand{\dc}{\mathcal D}
\newcommand{\hf}{\widehat}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sinc}{\operatorname{sinc}}

\allowdisplaybreaks[1]
\title{\bfseries Hausdorff dimension of distance sets at and below the Falconer threshold}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-2.6em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
Let $d\ge2$. We prove that two compact subsets of $\R^d$, each of Hausdorff dimension at
least $d/2$, determine a set of distances of Hausdorff dimension one. For a single set of
dimension $d/2$, this removes the packing dimension hypothesis from the unpinned consequence
of Shmerkin and Wang~\cite[Theorem~1.4]{SW}. More generally, any Borel set of pairs of positive
measure for a product of two $s$-Frostman probabilities determines distances of dimension at
least $2s-d+1$ when $(d-1)/2<s\le d/2$. We adapt the angular estimates of OpenAI~\cite{OAI}
to this range and compare successive frequency blocks by a positive kernel.
\end{abstract}

\begingroup
\small
\linespread{0.94}\selectfont
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}
\subsection{Background and motivation}

For $x,y\in\R^d$ let $D(x,y)=|x-y|$. Given compact sets $E,F\subset\R^d$, write
$$
\Delta(E,F)=D(E\times F),\quad \Delta(E)=\Delta(E,E),\quad
\Delta_x(F)=\{|x-y|:y\in F\}.
$$
The distance problem of Falconer~\cite{Falconer} asks how large $\Delta(E)$ must be in terms
of the Hausdorff dimension of $E$. In ambient dimension $d\ge2$, the threshold for positive
Lebesgue measure is now known. OpenAI~\cite[Theorem~1.1]{OAI} proved that $\Delta(E)$ has
positive length if $\hdim E>d/2$. Burstein, Iosevich and Yavicoli~\cite{BIY} gave another proof
and established further regularity properties of a measure on the distance set.

Already in the plane, a compact set of dimension one can determine a distance set of
length zero~\cite[pp.~3--4]{BIY}. Does $\Delta(E)$ nevertheless have Hausdorff dimension
one? Shmerkin and Wang~\cite[Theorem~1.4]{SW} obtained a stronger conclusion about individual
pins under the additional assumption $\pdim E=\hdim E=d/2$. For every $\eta>0$ they proved
$$
\hdim\{x\in E:\hdim\Delta_x(E)<1-\eta\}<d/2 .
$$
In particular $\hdim\Delta(E)=1$ in that case. The packing dimension hypothesis rules out
sets with large discrepancies between upper and lower dimensional behaviour across scales.
For a comparison with results above the threshold, see~\cite[Section~1.7]{BIY}.

We address the unpinned question without a packing dimension assumption. We also allow the
two points to range over different sets and impose a measurable restriction on the pairs.

\subsection{Main results}

A Borel probability $\mu$ on $\R^d$ is $s$-Frostman if
$\mu(B(x,r))\le C_\mu r^s$ for every $x\in\R^d$ and $0<r\le1$.
For a set $\pairs\subset\R^d\times\R^d$ write
$D(\pairs)=\{|x-y|:(x,y)\in\pairs\}$.

\begin{theorem}\label{th:main}
Let $d\ge2$ and $(d-1)/2<s\le d/2$. If $\mu$ and $\nu$ are $s$-Frostman
probabilities on $\R^d$, then every Borel set $\pairs$ with
$(\mu\otimes\nu)(\pairs)>0$ satisfies
\begin{equation}\label{eq:pair}
\hdim D(\pairs)\ge 2s-d+1 .
\end{equation}
\end{theorem}

\begin{corollary}\label{co:main}
For nonempty compact sets $E,F\subset\R^d$ with $d\ge2$, we have
$$
\hdim\Delta(E,F)\ge\min\{1,2a-d+1\},\quad a=\min\{\hdim E,\hdim F\}.
$$
In particular, $\hdim\Delta(E)=1$ whenever $\hdim E=d/2$.
\end{corollary}

\begin{proof}
If $a>(d-1)/2$, choose $(d-1)/2<s<\min\{a,d/2\}$. By Frostman's lemma~\cite{Mattila},
each set supports an $s$-Frostman probability. Apply Theorem~\ref{th:main} to $E\times F$
and let $s$ increase to $\min\{a,d/2\}$. This argument does not require an $a$-Frostman
probability at the limiting exponent. When $a\le(d-1)/2$ the bound is immediate.
\end{proof}

For example, taking $\pairs=D^{-1}(B)$ in Theorem~\ref{th:main} shows that every Borel set
$B$ of positive $D_\#(\mu\otimes\nu)$-measure has dimension at least $2s-d+1$.
A single pin specifies a set of product measure zero. The theorem leaves open the behaviour
of the distance set at such a pin.

The exponent in \eqref{eq:pair} can be seen in two parts of the proof. Work with a slope
$u<s$ and write $\theta=2u-d+1$. Over $l$ scales, averaging a projected collision at
resolution $2^{-l}$ against a $u$-dimensional family of directions incurs a Fourier loss
$2^{(d-2u)l}$. The resulting bound has length factor $2^{-\theta l}$. In the reverse
passage, stationary phase for two independent spherical integrals contributes
$2^{-(d-1)l}$. These factors satisfy
$$
2^{-(d-1)l}2^{-\theta l}=2^{-2ul}.
$$
We therefore use $2^{2ul}$ to normalize the angular integral and $2^{\theta l}$ to normalize
the collision count. This keeps the same power of the scale in both passages.

A second issue is that estimates on individual frequency shells may involve different
measures. We choose one decomposition at each finest depth and use nested products of
angular cutoffs at all smaller depths. This gives a decreasing family of positive measures
at that finest depth. A triangular Fourier weight has a nonnegative inverse transform,
so it allows comparison of low frequencies for consecutive members of this family.
For each target exponent we can then retain a fixed positive part of $\pairs$ through
all sufficiently fine decompositions.

\subsection{Organization}

Section~\ref{sec:geom} obtains the two directional estimates on a common subset of
$\pairs$. Section~\ref{sec:tests} constructs the angular cutoffs. In Section~\ref{sec:states}
we relate the weighted distance measure to angular integrals and prove the graph estimate.
Section~\ref{sec:iteration} establishes the recursive bounds. Section~\ref{sec:finish}
combines the frequency blocks and proves Theorem~\ref{th:main}.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item The symbols $\hdim$ and $\pdim$ denote Hausdorff and packing dimension.
For a measure $\rho$ we write $\rho|_X$ for its restriction to $X$, without normalization,
and $D_\#\rho$ for its image under $D$ when $\rho$ is a measure on pairs.
\item We write $\hf\rho(\xi)=\int e^{-ix\cdot\xi}\,d\rho(x)$ and
$I_t(\rho)=\iint |x-y|^{-t}\,d\rho(x)\,d\rho(y)$. Surface measure on $\Sp$ is denoted by $dw$.
\item For $x\ne y$ set $e(x,y)=(x-y)/D(x,y)$. For a set $\Gamma$ of pairs,
$\Gamma_x=\{y:(x,y)\in\Gamma\}$ and $\Gamma^y=\{x:(x,y)\in\Gamma\}$.
\item We write $A\lesssim B$ if $A\le CB$ with $C$ independent of the varying scales,
and $A\sim B$ if both inequalities hold. We specify the dependence of scale exponents
in Section~\ref{sec:tests}.
\end{itemize}

\section{Directional estimates on a common set of pairs}\label{sec:geom}

\subsection{Reduction to separated supports}

For the proof of Theorem~\ref{th:main}, let $d_0$ be the original ambient dimension and
$s_0$ the given Frostman exponent. Fix
\begin{equation}\label{eq:goal}
0<t<2s_0-d_0+1 .
\end{equation}
Our aim is to find a nonzero measure of finite $t$-energy supported on the distance image
of a compact subset of $\pairs$. By inner regularity we may first replace $\pairs$ by
a compact subset of positive product measure.

Let $V$ be an affine subspace of least dimension $d$ such that
$(\mu\otimes\nu)(\pairs\cap(V\times V))>0$. Identify $V$ isometrically with $\R^d$,
restrict the two laws to $V$ and replace $\pairs$ by $\pairs\cap(V\times V)$.
The laws are nonatomic, so $d\ge1$. In this section, whenever we restrict a starting
probability to a set of positive mass we normalize it again. We intersect the relation
with the corresponding product of the restricted sets and the two actual supports.
All similarities act on both coordinates.

If $d=1$, a fibre of positive mass exists by Fubini. On each of the two half-lines
issuing from its fixed endpoint the distance map is an isometry. At least one half-line
therefore gives a set of distances of dimension at least $s_0>t$. Here we used
$s_0\le d_0-1$. This proves the required dimension bound in this case.

Suppose $d\ge2$. We can choose $u$ satisfying
\begin{equation}\label{eq:slope}
\frac{d-1+t}{2}<u<\min\{s_0,d/2\},\quad
b=d-2u,\quad \theta=1-b=2u-d+1 .
\end{equation}
Indeed $d\le d_0$ and \eqref{eq:goal} imply both strict inequalities needed for this
choice. In particular $0<b<1$ and $0<t<\theta$.

\begin{lemma}\label{le:geom}
After further restrictions and a common similarity, the two supports lie in the interior
of a unit cube, are a fixed positive distance apart and have all cross directions in a
spherical cap of arbitrarily small fixed aperture. There is a Borel set
$\Gamma\subset\pairs$ of positive product measure with the following property.
Each of the measures
$$
e(x,\cdot)_\#(\nu|_{\Gamma_x}),\quad
e(\cdot,y)_\#(\mu|_{\Gamma^y})
$$
satisfies, uniformly in the fixed endpoint,
\begin{equation}\label{eq:caps}
\xi(B(w,r))\lesssim r^u\quad(w\in\Sp,\ 0<r\le1).
\end{equation}
\end{lemma}

\begin{proof}
Let $k=\lceil d/2\rceil$ and choose $u<u_1<u_2<\min\{s_0,d/2\}$.
Then $k-1<u<u_2<k$. Before choosing separated supports, discard points on each side
whose opposite fibre has zero measure. Fubini shows that the discarded pairs have
product measure zero. In particular any positive-mass set on either side now meets a
positive mass of pairs in $\pairs$.

We will localize the relation to two small closed balls. The complement of the diagonal
is covered by a countable collection of products of such balls in which the radii are
less than a prescribed small fraction of the distance between the centres. Since the
diagonal is null, some product retains positive mass in the relation. A common similarity
then gives the required geometry, with separation comparable to one. We apply this
localization separately in the following two cases.

\medskip
\noindent\textit{Neither law charges an affine $k$-plane.}
Localize as above. Both restricted laws have finite $u_2$-energy since $u_2<s_0$.
Ren's radial projection theorem~\cite[Proposition~9.1]{Ren} applies with energy exponent
$u_2$ and dimension loss $u_2-u_1$. For $\mu$-almost every $x$, every set of positive
$\nu$-measure has radial image from $x$ of dimension at least $u_1$.
Thus the direction law $\xi_x=e(x,\cdot)_\#\nu$ gives zero mass to any Borel set of
dimension at most $u$. The change of sign in the radial direction preserves dimension.

For such an $x$, consider the directions $w$ for which
$\xi_x(B(w,2^{-j}))>2^{-ju}$. A maximal disjoint family of these balls has at most
$2^{ju}$ members. Tripling the radii covers all the exceptional centres.
The limsup of these exceptional sets has Hausdorff dimension at most $u$, since at any
exponent $v>u$ the cost of covering the tail is bounded by
$C_v\sum_{j\ge J}2^{-j(v-u)}$. It is therefore $\xi_x$-null.

By Fubini, almost every pair passes the bound at its own direction at every sufficiently
fine dyadic scale. The tests are Borel by integration of Borel functions. Apply the same
argument with $\mu,\nu$ interchanged. Taking a common lower cutoff on $j$ sufficiently
large leaves a positive part of $\pairs$ on which both bounds hold at all finer scales.
If a cap meets a retained fibre, centre a cap of twice its radius at a retained direction.
Comparison with the next larger dyadic cap gives \eqref{eq:caps}, with the total mass
bound covering the remaining scales.

\medskip
\noindent\textit{One law charges an affine $k$-plane.}
Interchange the laws and transpose $\pairs$ if necessary so that $\mu(H)>0$ for an affine
$k$-plane $H$. Since $k<d$, the choice of $V$ implies
$(\mu\otimes\nu)(\pairs\cap(H\times H))=0$.
The positive-fibre restriction gives positive mass to $\pairs\cap(H\times H^c)$.
Restrict the first law to $H$ and the second to $\{y:\dist(y,H)\ge c\}$ with $c>0$
small enough to retain positive mass in $\pairs$. We may now localize to separated balls.

Let $H_0$ be the direction space of $H$. For a fixed $y$ on the second side and
$w=e(x,y)$ with $x\in H\cap\supp\mu$, we have
$$
x=y+\frac{\dist(y,H)}{|\pi_{H_0^\perp}w|}w .
$$
The denominator is bounded away from zero on these directions. Hence the inverse
radial map is uniformly Lipschitz there. In particular a tube of radius $r$ around
any line through $y$ has $\mu$-mass $O(r^{u_1})$, by the Frostman bound and separation.

Write $T_{xy}(r)$ for the closed $r$-neighbourhood of the line through $x,y$.
For $y'\ne y$, the two expressions for the area of the triangle $xyy'$ give
$$
\dist(x,yy')=\frac{|x-y|}{|y-y'|}\dist(y',xy).
$$
By Tonelli and the tube estimate just proved,
\begin{equation}\label{eq:reverse}
\begin{aligned}
\iint \nu(T_{xy}(r))\,d\mu(x)\,d\nu(y)
&\le \iint\mu(T_{yy'}(Cr/|y-y'|))\,d\nu(y)\,d\nu(y')\\
&\lesssim r^{u_1}I_{u_1}(\nu).
\end{aligned}
\end{equation}
The energy is finite because $u_1<s_0$. Discard pairs in $\pairs$ for which
$\nu(T_{xy}(2^{-j}))>M2^{-ju}$ at some $j\ge0$. Their mass is
$O(M^{-1}\sum_{j\ge0}2^{-j(u_1-u)})$ by \eqref{eq:reverse}.
Choose $M$ large enough to leave positive mass. For fixed $x$, the preimage of any cap
of radius $r$ containing a retained direction $e(x,y)$ lies in $T_{xy}(Cr)$.
Dyadic comparison proves the other bound in \eqref{eq:caps}.
\end{proof}

\subsection{The Fourier estimate needed for the theorem}

After these reductions, the weight $D^{-(d-1)/2}$ is bounded above and below by
positive constants on the product of the supports. For a compact set $K\subset\Gamma$
of positive product measure, define
$$
\lambda_K=D_\#\left(D^{-(d-1)/2}\ind_K\,(\mu\otimes\nu)\right).
$$
It suffices to find such a $K$ and some $\epsilon<\theta-t$ for which
\begin{equation}\label{eq:objective}
\int_{|r|\le 2^{N-1}}|\hf{\lambda_K}(r)|^2\,dr\lesssim 2^{(b+\epsilon)N}
\end{equation}
for every sufficiently large $N$. Indeed $b+\epsilon+t-1<0$, which allows summation
in the Fourier formula for $I_t(\lambda_K)$.

The difficulty in using \eqref{eq:objective} directly is that the indicator of $K$ can
couple the two spatial variables. In the oscillatory estimates we will use products of
two functions, one for each endpoint, evaluated at the common direction. We choose $K$
only after estimating the mass lost by those products. The resulting comparison with
$\lambda_K$ will be made in physical space.

\section{Mass profiles and directional cutoffs}\label{sec:tests}

Fix $u,b,\theta$ as in \eqref{eq:slope}. Choose a small $\kappa>0$, depending on $d$,
and then $0<\sigma\ll_{d,\kappa}\kappa$. In particular we take $101\kappa<1$
and $100\sigma<\kappa$. Let $R=2^N$, where $N$ is sufficiently large after both choices.
All depths are integers between $0$ and $N$. A factor $R^{o(1)}$ is bounded by
$R^{\epsilon_N}$ with $\epsilon_N\to0$ at fixed parameters, uniformly over the classes,
depths and cells in the estimate. This includes fixed powers of $N$.
The constants in $O_d(\sigma)$ and $O_d(\kappa+\sigma/\kappa)$ depend only on $d$.
Multiplicative constants and the rate in $o(1)$ may also depend on the fixed parameters,
the Frostman constants and the initial geometry.

\subsection{The choice of slope in the mass profile}

Use the same translated dyadic grid for both laws, with the supports in a single unit
cube and all boundaries null for both laws. Such a translation exists since in each
coordinate only countably many parallel hyperplanes can have positive mass.
Apply~\cite[Lemma~3.1]{OAI} to $\mu$ and $\nu$ separately, with parameter $\sigma$.
On either side the retained classes are disjoint, number $R^{o(1)}$, and have total
mass at least $1-R^{-\sigma+o(1)}$.

In one class $C$ let $\rho$ be its normalized probability. A cube is occupied if it has
positive $\rho$-mass. The lemma gives a nondecreasing $d$-Lipschitz function
$m:[0,1]\to[0,d]$ with $m(0)=0$. Define
\begin{equation}\label{eq:profile}
M(j)=R^{-m(j/N)},\quad A_j=m(j/N)-uj/N,\quad I(g,p)=m(p/N)-m(g/N).
\end{equation}
Every occupied depth-$j$ cube has mass between $M(j)R^{-C_d\sigma}$ and
$M(j)R^{C_d\sigma}$. By the Frostman bound and~\cite[(3.2)]{OAI},
\begin{equation}\label{eq:profileprop}
A_0=0,\quad A_j\ge -C_d\sigma,\quad |A_i-A_j|\le d|i-j|/N .
\end{equation}
Indeed the original ball exponent is $s_0>u$ and its fixed constant is absorbed for
large $N$. We will need no strictly positive lower bound for $A_j$.

Let $c_Q$ denote the centre of a cube $Q$. For $g\le p$, a ball of radius $C2^{-g}$
meets $O_{C,d}(1)$ depth-$g$ cubes. Comparing their total mass with the minimum mass
of an occupied depth-$p$ cube gives
\begin{equation}\label{eq:centres}
\#\{Q\text{ occupied at depth }p:c_Q\in B(z,C2^{-g})\}
\lesssim R^{I(g,p)+O_d(\sigma)} .
\end{equation}
We use two differences of the profile,
$$
k(g,p)=A_p-\min_{g\le j\le p}A_j,\quad
\ell(p,h)=A_p-\min_{p\le j\le h}A_j .
$$
For an occupied depth-$p$ cube $Q$, write $\rho_Q=\rho|_Q/\rho(Q)$.
Let $\alpha$ be its image under $z\mapsto 2^p(z-c_Q)$. For $p\le h$ and $H=2^{h-p}$,
\begin{equation}\label{eq:conditional}
\alpha(B(z,r))\lesssim R^{\ell(p,h)+O_d(\sigma)}r^u,\quad H^{-1}\le r\le1.
\end{equation}
At depth $j\in[p,h]$ the relevant mass ratio is at most
$R^{-I(p,j)+O_d(\sigma)}=2^{-u(j-p)}R^{A_p-A_j+O_d(\sigma)}$.
Comparison with dyadic radii proves \eqref{eq:conditional}. Only in this conditional
probability do we divide by the actual mass of $Q$. The Fourier integrals in
Section~\ref{sec:states} will instead use $M(p)$.

\subsection{The two directional tests}

Following~\cite[Definition~6.2]{OAI}, define
$$
J=\lceil100(1/\kappa+1/\sigma)+100\rceil,\quad
W_i(j)=(2-i/J)2^{-j} R^{500\sigma},\quad 0\le i\le J .
$$
For each test $\mathfrak t$, the direction $w\in\Sp$ is tested at an occupied cube $Q$
of depth $p$, called its anchor. Write $G_{i,\mathfrak t}(Q)$ for the directions
satisfying the indicated inequality at level $i$.

\begin{enumerate}
\item For a parallel test $[g,p]$, the number of occupied depth-$p$ centres in
$B(c_Q,10(d+1)2^{-g})$ within distance $W_i(p)$ of the line $c_Q+\R w$ must be at most
$R^{k(g,p)+C_d\sigma}$.
\item For a projection test $[p,h]$, require
\begin{equation}\label{eq:project}
(\rho_Q\otimes\rho_Q)\{(z,z'):|(z-z')\cdot w|\le W_i(h)\}
\le 2^{-\theta(h-p)}R^{\ell(p,h)+C_d\sigma}.
\end{equation}
\end{enumerate}
The type and the interval together specify the test. Its length is the interval width.
We write $G_{i,\mathfrak t}(x)$ for the set associated with the anchor cube containing
$x$, and use the empty set for unoccupied cubes. In \eqref{eq:project} the probability
is taken before restricting the pairs in any way. This allows us to apply the test to
an entire pair of smaller cubes using one direction.

\begin{lemma}\label{le:exception}
For $C_d$ sufficiently large the following holds for every spherical subprobability
$\xi$ satisfying \eqref{eq:caps} with the fixed constant from Lemma~\ref{le:geom}.
For each test $\mathfrak t$ and each occupied anchor cube $Q$,
$$
\xi(\Sp\setminus G_{0,\mathfrak t}(Q))\le R^{-\sigma}.
$$
The bound is uniform in these choices.
\end{lemma}

\begin{proof}
For a parallel test group the other centres by distance $\sim2^{-j}$ from $c_Q$.
Here $g\le j\le p$ up to bounded shifts at either end. Each such centre contributes
at most $C2^{-u(p-j)}R^{500u\sigma}$ to the mean count by \eqref{eq:caps} applied to
the two caps about its direction and the opposite direction. Use the mass bound one if
the cap radius exceeds one. The number of centres is bounded by \eqref{eq:centres}.
Thus the mean count, including the centre itself, is at most
$$
1+C\sum_{j=g}^p R^{I(j,p)-u(p-j)/N+O_d(\sigma)}
\lesssim (N+1) R^{k(g,p)+O_d(\sigma)},
$$
since $I(j,p)-u(p-j)/N=A_p-A_j$. The bounded changes of depth affect only constants.
Markov's inequality gives the result for this test.

For the projection test we need the dependence on the Fourier cutoff $H$ in the
following variant of~\cite[Lemma~6.3]{OAI}. With $\alpha$ as in
\eqref{eq:conditional} and $K=R^{\ell(p,h)+O_d(\sigma)}$, enlarged so that $K\ge1$, we have
\begin{equation}\label{eq:spherical}
\int_{-H}^H\int_{\Sp}|\hf\alpha(rw)|^2\,d\xi(w)\,dr
\lesssim K(1+\log H)H^b .
\end{equation}
To verify this, restrict to $B\le |r|\le\min(2B,H)$, where $1\le B\le H$ is dyadic.
The image of $dr\,d\xi(w)$ under $(r,w)\mapsto rw$ has total mass $O(B)$ and gives
mass $O(B^{-u})$ to every unit ball. Indeed its preimage has radial length $O(1)$ and
directions in at most two caps of radius $O(B^{-1})$.

Choose a smooth compactly supported function equal to one on the fixed ball containing
$\supp\alpha$. Fourier inversion and Cauchy--Schwarz give
$|\hf\alpha|^2\lesssim|\hf\alpha|^2*\Phi$ for a fixed nonnegative rapidly decreasing
function $\Phi$. Convolving the annular measure with $\Phi$ gives a density
$O(B^{-u})$ by summing over unit cubes. Outside $|z|\le4B$ it is
$O_M(B(1+|z|)^{-M})$ for every $M$. On the ball a Gaussian majorant gives
$$
\begin{aligned}
\int_{|z|\le4B}|\hf\alpha(z)|^2\,dz
&\lesssim B^d\iint e^{-cB^2|x-y|^2}\,d\alpha(x)\,d\alpha(y)\\
&\lesssim K B^{d-u}.
\end{aligned}
$$
The last estimate uses \eqref{eq:conditional} at radius $1/B$ and its dyadic
enlargements, followed by the total mass bound beyond radius one. Taking $M>d+1$
for the tail yields an annular bound $O(KB^{d-2u})=O(KB^b)$.
Summation, including the bounded contribution from $|r|\le1$, proves \eqref{eq:spherical}.

In the rescaled cube the tolerance is $\epsilon=2H^{-1}R^{500\sigma}$.
With $\sinc z=\sin(z)/z$ extended continuously at zero, a constant multiple of
$\sinc^2(z/(2\epsilon))$ majorizes $\ind_{[-\epsilon,\epsilon]}(z)$.
Its Fourier transform is nonnegative, supported in $[-1/\epsilon,1/\epsilon]\subset[-H,H]$
and bounded by $C\epsilon$. By Fourier inversion the mean collision probability in
\eqref{eq:project} is therefore at most
$$
C\epsilon K(1+\log H)H^b
\lesssim (1+\log H) 2^{-\theta(h-p)}R^{\ell(p,h)+O_d(\sigma)} .
$$
Choose the threshold constant $C_d$ in both tests larger than the dimensional constants
in these exponents by at least three. Markov's inequality now gives the asserted loss.
\end{proof}

\subsection{Smooth cutoffs and nested lists}

For a test of length $l$ let $D_l=\max\{1,2^lR^{-50\sigma}\}$. We use even angular
cutoffs $w_{i,\mathfrak t}(x,w)$ with $0\le i<J$, constant in $x$ on each anchor cube.
On occupied cubes they satisfy
\begin{equation}\label{eq:mask}
\begin{aligned}
&0\le w_{i,\mathfrak t}\le1,\quad
w_{i,\mathfrak t}=1\ \text{on }G_{i,\mathfrak t},\quad
\supp_w w_{i,\mathfrak t}\subset G_{i+1,\mathfrak t},\\
&\|w_{i,\mathfrak t}(x,\cdot)\|_{C^j(\Sp)}\lesssim_j D_l^j .
\end{aligned}
\end{equation}
In fact a $c/D_l$ neighbourhood of $G_{i,\mathfrak t}$ is contained in
$G_{i+1,\mathfrak t}$ for a small fixed $c>0$. The change of the tested distance is at
most $C2^{-g}/D_l$ in the parallel test and $C2^{-p}/D_l$ in the projection test.
These are at most $C2^{-j'}R^{50\sigma}$, with $j'=p$ and $j'=h$, respectively.
For large $N$ this is less than half the width difference
$J^{-1}2^{-j'}R^{500\sigma}$. The numerical thresholds do not depend on $i$.
Smoothing the indicator of a slightly smaller neighbourhood on the sphere gives
\eqref{eq:mask}, as in~\cite[Lemma~6.5]{OAI}. We fix each cutoff once for the given
class and $N$.

Let $q=\lceil\kappa N\rceil$. Partition the integers from $0$ to $N$ into consecutive
blocks of $q$ indices, with the last block possibly shorter. Choose a minimizer of $A_j$
in each block. For any interval $[a,h]$ of width greater than $100q$, select a depth $p$
minimizing $A_j$ among representatives of blocks wholly contained in $[a+q,h-q]$.
All ties are resolved once for each block and interval. The union of the eligible blocks
is an interval beginning at or before $a+2q$ and ending at or after $h-2q$.
Throughout that interval $A_j\ge A_p$.

For this choice set $l=\min\{p-a,h-p\}$. Include the parallel tests $[g,p]$ for
$p-l\le g<p$ and, if $2p>a+h$, the projection test $[p,h]$.
Following~\cite[Section~6.6]{OAI}, let $\ma(a,h)$ be the union of the tests selected
by all subintervals of $[a,h]$ of width greater than $100q$, with repetitions deleted.
We will use three consequences.
\begin{enumerate}
\item The lists are nested under inclusion of intervals.
\item There are $O(1/\kappa)$ possible anchor depths and only polynomially many tests.
\item Each test of length $l'$ anchored at $p$ has an originating subinterval containing
$[p-l',p+l']$. The same subinterval contributes all parallel tests $[g,p]$ with
$p-l'\le g<p$. In particular every length in $\ma(a,h)$ is at most $(h-a)/2$.
\end{enumerate}
These facts follow from the fixed selections and the definition of $l$. They hold for
each class separately, even when the two classes have different profiles.

\section{From a distance shell to angular integrals}\label{sec:states}

\subsection{Symbols and normalization}

We specify the oscillatory input from~\cite[Section~7]{OAI}. For a list $\mathcal L$
of at most $N^{C_*}$ tests, a level $i<J$ and a fixed nonnegative integer $B$, an
admissible symbol on a class has the form
$$
B_x(w)=f(x)\varphi(w)
\prod_{\mathfrak t\in\mathcal L}
D_{l_{\mathfrak t}}^{-|\alpha_{\mathfrak t}|}
\Omega^{\alpha_{\mathfrak t}}w_{i,\mathfrak t}(x,w),
\quad \sum_{\mathfrak t\in\mathcal L}|\alpha_{\mathfrak t}|\le B .
$$
Here $l_{\mathfrak t}$ is the test length, the words $\Omega^\alpha$ are products
of the rotation fields $w_j\partial_{w_k}-w_k\partial_{w_j}$, and $|f|\le1$ is
measurable. The smooth angular factor $\varphi$ has fixed bounds on all required
derivatives. We allow complex conjugates and empty products.
The bounds, $C_*$ and $B$ are independent of $N$. No symbol depends on the radius
in frequency space.

If $L$ is the largest test length, taken to be zero for an empty list, set
\begin{equation}\label{eq:dstar}
D_*=R^\sigma\max\{1,2^L R^{-50\sigma}\}.
\end{equation}
For each fixed $j$, the angular derivatives of order $j$ are bounded by $C_jD_*^j$,
also for products of a fixed number of symbols with maximal length $L$.
In fact \eqref{eq:mask} controls the factors with prescribed derivatives, and the
remaining factors have modulus at most one. For $j>0$ the polynomial number of terms
in the product rule is absorbed by $R^{j\sigma}$. Differentiating a cutoff preserves
its support condition in \eqref{eq:mask}. Thus a nonzero symbol imposes every test
in its list at level $i+1$.

For an occupied depth-$a$ cube $X$ define
$$
U_X(r,w)=\frac1{M_1(a)}\int_X e^{irw\cdot x} B_x(w)\,d\rho_1(x).
$$
Write $V_Y$ for the corresponding transform on a depth-$a$ cube $Y$ of a second class,
using $M_2,\rho_2$ and an independently chosen symbol. The classes may coincide.
Fix $\Psi\in C_c^\infty((1/4,4))$ nonnegative and at least one on $[1/2,2]$.
Write $d\lambda_v(r)=\Psi(2^{-v}r)2^{-v}\,dr$. For $a\le v$ define
\begin{equation}\label{eq:angular}
H(X,Y;a,v)=2^{2u(v-a)}
\int\left(\int_{\Sp}|U_X(r,w)|^2\,dw\right)
\left(\int_{\Sp}|V_Y(r,w)|^2\,dw\right)d\lambda_v(r).
\end{equation}
The two angular integrals are independent. In particular, factors anchored at depths
at most $a$ can be removed at bounded cost. They are independent of $x$ on $X$ or of
$y$ on $Y$, and their product is bounded. This removal will always be made after
passing to \eqref{eq:angular}.

\subsection{Conversion of a weighted distance measure}

Fix a power of two $K_d$ strictly between $1000(d+1)$ and $4000(d+1)$.
For two internal depth-$a$ cells, the separation condition is
\begin{equation}\label{eq:sep}
K_d 2^{-a}/8\le |c_X-c_Y|\le 4K_d 2^{-a}.
\end{equation}
It implies $D(x,y)\sim 2^{-a}$ on $X\times Y$, with all directions in a small cap.
At depth zero we also allow the two initial supports of Lemma~\ref{le:geom} inside
the same root cube. In that case constants may depend on their separation and aperture.

\begin{lemma}\label{le:conversion}
Assume this separation and let $m_x,n_y$ be products of undifferentiated cutoffs at the
same index $i<J$. Each list has at most $N^{C_*}$ entries counted with multiplicity,
where $C_*$ is fixed. Let $L$ be the greatest
length in the two lists, with $L=0$ when both are empty. Define
\begin{equation}\label{eq:zeta}
\zeta=D_\#\left(
\frac{m_x(e(x,y))n_y(e(x,y))}{(2^a D(x,y))^{(d-1)/2}}
\frac{(\rho_1|_X)\otimes(\rho_2|_Y)}{M_1(a)M_2(a)}
\right).
\end{equation}
If $v-a\ge20\sigma N$ and $L\le(v-a)/2+\sigma N$, then for every fixed $T>0$,
\begin{equation}\label{eq:convert}
2^{-a-b(v-a)}\int_{2^{v-1}}^{2^{v+1}}|\hf\zeta(r)|^2\,dr
\le R^{o(1)}\sup H(X,Y;a,v)+O(R^{-T}).
\end{equation}
The supremum uses the original lists and index, and fixed bounds on the number of
derivatives and the smooth angular factors, depending on $T$ and the fixed parameters.
\end{lemma}

\begin{proof}
We explain the applicability of the inverse sphere expansion in
\cite[Lemmas~7.5--7.6 and Proposition~7.4]{OAI}. Write $m_*=d-1$ and
$\Lambda=rD(x,y)$. On the indicated shell, $\Lambda\sim 2^{v-a}$ and
$$
D_*^2/\Lambda\lesssim
\max\{R^{2\sigma}2^{-(v-a)},R^{-96\sigma}\}\lesssim R^{-18\sigma}.
$$
Since $\Lambda\gtrsim R^{20\sigma}$ and $1\le D_*\le R^2$, condition (7.16)
of~\cite{OAI} holds with $c=10$ for sufficiently large $N$.
Thus the inverse expansion in~\cite[(7.17)]{OAI} applies to $m_x n_y$.
In that expansion choose a smooth $\psi$, $0\le\psi\le1$, equal to one on a fixed
neighbourhood of the directions in question and zero near their negatives.
The term of order $j$ in the expression for
$e^{irD}m_x(e)n_y(e)$ is
$$
\Lambda^{m_*/2-j}\int_{\Sp}
 e^{irw\cdot(x-y)}\psi(w)\,\mathcal B_j(m_x n_y)(w)\,dw ,
$$
where $\mathcal B_j$ is a global spherical differential operator of order at most $2j$.
The remainder can be made $O(R^{-T'})$ for any fixed $T'$ by using sufficiently
many terms. The derivative bounds \eqref{eq:dstar} suffice for this estimate.
No spatial derivative of the cutoffs is taken.

The weight in \eqref{eq:zeta} leaves the factor
$(r2^{-a})^{m_*/2-j}(2^aD)^{-j}$. The last factor separates into a sum of products
of bounded spatial factors with uniformly summable coefficients. Indeed after dilation
and translation of the separated cells it is smooth on a fixed neighbourhood of the
product. Multiplying by a smooth cutoff there and expanding in a Fourier series gives
this separation, also for the fixed outer supports.
The product rule for $\mathcal B_j$ produces at most polynomially many terms for fixed
$j$. On normalizing the differentiated masks, the extracted scales are paid for by
$$
2^{-j(v-a)}\max\{1,2^LR^{-50\sigma}\}^{2j}\le1 .
$$
The bound also holds for the empty list. This yields, at $r=2^v z$, $1/2\le z\le2$,
$$
\hf\zeta(-r)=
2^{m_*(v-a)/2}\sum_\alpha c_\alpha(z)
\int_{\Sp}\psi(w)U_{X,\alpha}(r,w)\overline{V_{Y,\alpha}(r,w)}\,dw
+O(R^{-T'}),
$$
where $\sum_\alpha\|c_\alpha\|_\infty\le R^{o(1)}$.
This is the separated expression of~\cite[(7.21)]{OAI}.
The symbols retain their lists. In estimating the remainder one first increases the
expansion order to absorb the model-normalized cell masses $R^{O_d(\sigma)}$.

Take the $L^2$ norm in $z$ and use Cauchy--Schwarz in $w$ before removing any
reached factors. The resulting squared integrals are bounded by the two angular
integrals in \eqref{eq:angular}. Since $\zeta$ is real, either frequency sign gives
the same squared modulus. The prefactor is exactly
$$
2^{-a-b(v-a)}\,2^v\,2^{m_*(v-a)}=2^{2u(v-a)} .
$$
Choosing $T'$ larger than $T$ by a fixed margin absorbs the shell length and proves
\eqref{eq:convert}. The change of slope affects this last normalization, while the
stationary phase exponent remains $(d-1)/2$.
\end{proof}

\subsection{The graph estimate}

For the remainder of this section the two transforms use the same class.
Separation is no longer required. The following estimate is the one-class graph
argument of~\cite[Section~8]{OAI} with the normalization in \eqref{eq:angular}.

\begin{lemma}\label{le:graph}
Let $L$ be the largest test length in the two symbols, or zero if both lists are empty.
Suppose $a<p<v$ and
$$
p-a\le v-p+2\sigma N,\quad L\le v-p+2\sigma N,\quad v-p\ge10\sigma N .
$$
For each endpoint fix a level and a parallel test $[g,p]$ with
$a\le g<p$ and $g\le a+2\sigma N$. Require the test to hold at that level wherever
the corresponding symbol is nonzero. The level and $g$ may differ between the two
endpoints. Then for any fixed $T>0$,
\begin{equation}\label{eq:graph}
H(X,Y;a,v)
\le R^{-2(A_p-A_a)+k(a,p)+O_d(\sigma)+o(1)}
\max_{P\subset X,\,Q\subset Y}H(P,Q;p,v)+O(R^{-T}).
\end{equation}
The maximum is over occupied depth-$p$ subcells with the original symbols restricted
to those subcells.
\end{lemma}

\begin{proof}
Split each transform at depth $p$, so the coefficient of each subcell transform is
$M(p)/M(a)=R^{-I(a,p)}$. In each angular integral insert a smooth nonnegative partition
of unity into $O_d(\delta^{-(d-1)})$ caps of bounded overlap and radius comparable to
$\delta=\min\{c,2^{a-p}R^{10\sigma}\}$, where $c$ is a small dimensional constant.
Choose the partition with derivatives of order $j$ bounded by
$C_j\delta^{-j}$. Fix two caps with centres $w_1,w_2$.
In the expansion of the squares use $(P,Q)$ as row labels and $(P',Q')$ as column
labels. Set $z_1=c_P-c_{P'}$, $z_2=c_Q-c_{Q'}$ and $\tau=2^{-p}R^{30\sigma}$.
Retain a term only if all four cell and cap incidences admit a point where the
corresponding symbol is nonzero and
\begin{equation}\label{eq:edge}
|\pi_{w_j^\perp}z_j|\le\tau\quad(j=1,2),\quad
|w_1\cdot z_1+w_2\cdot z_2|\le\tau .
\end{equation}
This selection is made for whole terms, so their angular amplitudes remain smooth.

To see the error bound in~\cite[Lemma~8.2]{OAI}, note that replacing centres by points
in the cells and caps changes the quantities in \eqref{eq:edge} by
$O(2^{-p}+2^{-a}\delta)=o(\tau)$. A failed scalar condition therefore permits
integration by parts in $2^{-v}r$ with gain $O((2^v\tau)^{-1})$.
For a failed perpendicular condition, take the unit vector in the direction of
$\pi_{w_j^\perp}z_j$ and project it onto the tangent spaces of the cap.
The phase derivative in this field has modulus $\gtrsim2^v\tau$ throughout the cap.
Higher derivatives are $O_j(2^{v-a})$, so each integration by parts costs at most a
constant times
$$
\frac{1+D_*+\delta^{-1}+2^{-a}/\tau}{2^v\tau}.
$$
The last term in the numerator comes from differentiating reciprocal phase derivatives.
The assumptions imply $\delta^{-1}\lesssim1+2^{v-p}R^{-8\sigma}$,
$2^{-a}/\tau\le 2^{v-p}R^{-28\sigma}$ and
$D_*\le\max\{R^\sigma,2^{v-p}R^{-47\sigma}\}$.
As $2^v\tau=2^{v-p}R^{30\sigma}$, the ratio is $O(R^{-c'\sigma})$ for an absolute
$c'>0$. Repeated integration absorbs all cell and cap counts, which are bounded by
fixed powers of $R$. Hence the total error is $O(R^{-T})$.

In a fixed row, group the possible $P'$ by their depth-$g$ ancestors.
There are at most $2^{d(g-a)}\le R^{2d\sigma}$ such groups. In each nonempty group
choose a witness cell and a direction in its cap where the symbol is nonzero.
All other candidate centres in that group are within $\sqrt d\,2^{-g}$ of this centre
and within $O_d(\tau+2^{-g}\delta)$ of the line through it in the witness direction.
This follows by subtracting the two perpendicular constraints in \eqref{eq:edge}
and then changing direction within the cap. The latter width is smaller than
$2^{-p}R^{500\sigma}$ for large $N$. Thus the parallel test bounds the group size
by $R^{k(g,p)+C_d\sigma}\le R^{k(a,p)+C_d\sigma}$.
With $P'$ fixed, the scalar and remaining perpendicular constraints locate $c_{Q'}$
in a ball of radius $O_d(\tau)$, leaving $O_d(R^{30d\sigma})$ choices.
For a fixed column the displacements change sign and the other two incidences supply
the witnesses, giving the identical bound.

Apply $2|AB|\le |A|^2+|B|^2$ to the products indexed by retained edges.
The bound on both degrees costs $R^{k(a,p)+O_d(\sigma)}$. The nonnegative angular
partitions sum to one, and \eqref{eq:centres} bounds the number of row or column
labels by $R^{2I(a,p)+O_d(\sigma)}$. Apart from these losses the four splitting
factors, the count of labels and the change of normalization give
\begin{equation}\label{eq:normalize}
2^{2u(p-a)} R^{-4I(a,p)} R^{2I(a,p)}
= R^{-2(A_p-A_a)} .
\end{equation}
This proves \eqref{eq:graph}.
\end{proof}

\section{The multiscale estimate}\label{sec:iteration}

\subsection{Distance counts and angular integrals}

In this section all measures in a given estimate come from one regular class $\rho$.
Two quantities enter the iteration. We describe their normalizations and the tests that
remain when an interval is shortened.

For separated depth-$a$ cells $X,Y$, restrict $\rho|_X\otimes\rho|_Y$ to the pairs
$(x,y)$ for which $e(x,y)$ passes all the tests in $\ma(a,h)$ at level $i$ at both
endpoints. Denote the unnormalized restriction by $\gamma_i$, suppressing the cells
and depths. Our distance count is
\begin{equation}\label{eq:collision}
\dc_i(a,h)=\frac{2^{\theta(h-a)}}{M(a)^4}
\iint\ind_{\{|D(x,y)-D(x',y')|\le C_0 2^{-h}\}}\,
d\gamma_i(x,y)\,d\gamma_i(x',y'),\quad C_0=100(d+1).
\end{equation}

For an angular integral we retain a base interval $B=[a_0,h_0]$ in addition to the
current interval $[a,v]$, subject to
\begin{equation}\label{eq:base}
0\le a_0\le a\le v\le h_0\le N,\quad h_0-v\le\sigma N .
\end{equation}
Write $\hc_i^B(a,v)$ for \eqref{eq:angular} on two occupied depth-$a$ cubes, possibly
equal. At each endpoint the symbol has index $i$, and its list consists of precisely
those tests in $\ma(a_0,h_0)$ whose anchors are strictly deeper than $a$.
In particular, changing the current left endpoint deletes only the factors already
reached. The allowance $h_0-v\le\sigma N$ in~\cite[Definition~9.2]{OAI} will let us
use a single list on an entire block of frequencies.

\begin{proposition}\label{pr:angular}
Let $v>100q$ and $v\le L\le\min\{N,v+\sigma N\}$. For the root cube paired with itself
and base $[0,L]$, we have
\begin{equation}\label{eq:mainangular}
\hc_0^{[0,L]}(0,v)\le R^{O_d(\kappa+\sigma/\kappa)+o(1)} .
\end{equation}
The bound is uniform in the regular class, the indicated depths and all symbols with
fixed derivative bounds as in Section~\ref{sec:states}.
\end{proposition}

We prove the proposition by adapting~\cite[Sections~9--10]{OAI}. An interval of width
at most $100q$ is terminal. In that range either quantity is bounded by
$R^{O_d(\kappa+\sigma)+o(1)}$, by the mass comparisons on cells, the symbol bounds
and $q/N=\kappa+O(1/N)$.

For longer intervals we reduce the quantity under consideration to a sum of quantities
on shorter intervals. Each term moving the left endpoint from $a$ to $a'$ has a
multiplier of the form
\begin{equation}\label{eq:transition}
R^{-2(A_{a'}-A_a)+c+O_d(\sigma)+o(1)} .
\end{equation}
Here $c$ is recorded in the last column below. In the low-frequency row the multiplier
is only $R^{o(1)}$, with no $O_d(\sigma)$ loss. A maximum over eligible cells or a
supremum over admissible symbols is understood on the right. The table uses $p$ for a
selected anchor, $z$ for the candidate splitting depth in \eqref{eq:split}, and $a'$
in the far case for the depth determined by the two displacements.
$$
\begin{array}{llll}
\hline
\text{Reduction}&\text{Initial quantity}&\text{Resulting quantity}&c\\
\hline
\text{Suffix}&\dc_i(a,h)&\dc_{i+1}(a,p)&\ell(p,h)\\
\text{Low frequency}&\dc_i(a,h)&\dc_{i+1}(a,v)&0\\
\text{High frequency}&\dc_i(a,h)&\hc_i^{[a,h]}(p,v)&k(a,p)\\
\text{Direct}&\hc_i^B(a,v)&\hc_i^B(p,v)&k(a,p)\\
\text{Near}&\hc_i^B(a,v)&\hc_i^B(z,v)&0\\
\text{Far}&\hc_i^B(a,v)&\dc_{i+1}(a',v)&0\\
\hline
\end{array}
$$
There are polynomially many choices of depths at any step. We allow an additive
$O(R^{-T})$ in oscillatory estimates for any fixed $T$, and a stopping term
$R^{O_d(\sigma)}$ from the lowest frequencies. We justify the reductions before
summing their costs.

\subsection{Estimates for positive measures on the line}

Let $\lambda$ be a finite positive measure and set
$b_j=\lambda([j\epsilon,(j+1)\epsilon))$. The sum $\sum_j b_j^2$ is at most
the mass of the pairs with distance at most $\epsilon$. A window of length $C\epsilon$
for the difference of two points, centred anywhere, has mass at most
$C'\sum_j b_j^2$. In fact only $O_C(1)$ offsets $l$ are possible, and
$\sum_j b_j b_{j+l}\le\sum_j b_j^2$. For a second positive measure $\lambda'$ with
bin masses $b'_j$, Cauchy--Schwarz at each offset and summation give
\begin{equation}\label{eq:binmix}
\iint \left(1+\frac{|s-s'|}{\epsilon}\right)^{-2}\,d\lambda(s)\,d\lambda'(s')
\lesssim \left(\sum_j b_j^2\right)^{1/2}\left(\sum_j (b'_j)^2\right)^{1/2}.
\end{equation}
We also use
\begin{equation}\label{eq:binfourier}
\iint\ind_{\{|s-s'|\le C\epsilon\}}\,d\lambda(s)\,d\lambda(s')
\lesssim_C\epsilon\int_{|r|\le1/\epsilon}|\hf\lambda(r)|^2\,dr .
\end{equation}
Choose $c>0$ sufficiently small in terms of $C$. The function
$\sinc^2(c(s-s')/\epsilon)$ is bounded below on this window and its Fourier transform
in the difference variable is nonnegative, bounded by $C'\epsilon$ and supported in
$[-1/\epsilon,1/\epsilon]$. Inversion proves \eqref{eq:binfourier}. These estimates
are also recorded in~\cite[Lemma~9.3]{OAI}.

\subsection{Reducing a distance count}

Let $p$ be the depth selected for the nonterminal interval $[a,h]$ in
Section~\ref{sec:tests}.

\medskip
\noindent\textit{The suffix case $2p>a+h$.}
Keep every pair $P,Q$ of depth-$p$ subcells meeting the restricted pair set and
choose one witnessing pair in each. Throughout $P\times Q$, writing $e_0$ for the
direction between their centres, we have
$$
D(x,y)=e_0\cdot(x-y)+O_d(2^{a-2p})=e_0\cdot(x-y)+O_d(2^{-h}).
$$
Indeed the Hessian is $O_d(2^a)$ by separation. The witness direction differs from
$e_0$ by $O_d(2^{a-p})$, so replacing $e_0$ by it in the projection of a displacement
within $Q$ also costs $O_d(2^{-h})$.

Fix $x,x'\in P$. The condition $|D(x,y)-D(x',y')|\le C_0 2^{-h}$ now restricts the
projection of $y-y'$ along the witness direction to a translated window of length
$O_d(2^{-h})$. The projection test $[p,h]$ on the full conditional law in $Q$ controls
the window centred at zero. The bin comparison above, with width $2^{-h}$, gives
the same bound up to constants at any centre. Thus the squared norm of the distance
bin vector for the full product $P\times Q$ at scale $2^{-h}$ is at most
$$
C B_1\rho(P)^2\rho(Q)^2,\quad B_1=2^{-\theta(h-p)}R^{\ell(p,h)+C_d\sigma}.
$$

Group the retained products according to the bin of width $2^{-p}$ containing their
centre distance, and let $m_j$ be the total mass of group $j$. Distances in a single
group lie in a fixed enlargement of its bin. The triangle inequality in $\ell^2$
within each group and bounded overlap of the enlarged bins show that the fine
collision mass is at most $C B_1\sum_j m_j^2$.

For every pair in a retained product, the anchor cubes of the tests in $\ma(a,p)$
agree with those of its witness. All these tests occur in the larger list and have
length at most $(p-a)/2$. The direction change $O_d(2^{a-p})$ therefore lies within
the neighbourhood used to obtain \eqref{eq:mask}. Every such pair passes the smaller
list at level $i+1$. Two distances in a single group differ by at most
$(1+4\sqrt d)2^{-p}<C_0 2^{-p}$. Hence
$$
\sum_j m_j^2\le M(a)^4 2^{-\theta(p-a)}\dc_{i+1}(a,p).
$$
Multiplying by the normalization in \eqref{eq:collision} gives the suffix row, since
$2^{\theta(h-a)}2^{-\theta(h-p)}2^{-\theta(p-a)}=1$.

\medskip
\noindent\textit{The prefix case $2p\le a+h$.}
Let $\zeta$ be as in \eqref{eq:zeta} with both laws equal to $\rho$ and with the
two level-$i$ products over $\ma(a,h)$. Since both products equal one on the
restricted pairs, separation gives $M(a)^{-2}D_\#\gamma_i\lesssim\zeta$ as positive
measures. Apply \eqref{eq:binfourier} to the dominating measure to obtain
\begin{equation}\label{eq:prefix}
\dc_i(a,h)\lesssim 2^{-a-b(h-a)}\int_{|r|\le2^h}|\hf\zeta(r)|^2\,dr .
\end{equation}
Frequencies below $2^a$ cost at most $R^{O_d(\sigma)}$ by total mass.
For $a<v\le h$ consider the positive shells $[2^{v-1},2^v]$ and use symmetry.

When $h-v\ge\sigma N$, a smooth majorant of the shell has inverse transform bounded
in modulus by $C2^v(1+2^v|s|)^{-2}$. The supports of the old cutoffs impose the
level-$(i+1)$ tests of $\ma(a,v)$ by list inclusion. The geometric weight is bounded
on the cells. Apply \eqref{eq:binmix} to bound this shell in \eqref{eq:prefix} by
$$
C2^{v-a-b(h-a)-\theta(v-a)}\dc_{i+1}(a,v)
=C2^{-b(h-v)}\dc_{i+1}(a,v).
$$
The denominator on both sides is exactly $M(a)^4$. No comparison with actual cell
masses enters this step, a fact needed when summing the low-frequency losses.

When $h-v<\sigma N$, we have $v-a>100q-\sigma N$ and the largest length is at most
$(h-a)/2$. Lemma~\ref{le:conversion} applies, leaving a factor $2^{-b(h-v)}\le1$.
The test $[a,p]$ is present, $v-p\ge(h-a)/2-\sigma N$, and both $p-a$ and the largest
length are at most $v-p+\sigma N$. We can therefore apply Lemma~\ref{le:graph}.
In the resulting positive angular integrals delete the factors anchored at depths
at most $p$. What remains is exactly the list for $\hc_i^{[a,h]}(p,v)$,
with $h-v<\sigma N$ as required by \eqref{eq:base}. The multiplier in
\eqref{eq:graph} gives $c=k(a,p)$.

\subsection{Reducing an angular integral}

Consider $\hc_i^B(a,v)$ on a nonterminal interval, with base as in \eqref{eq:base}.
Let $L$ be the largest remaining test length, with $L=0$ for an empty list. Set
\begin{equation}\label{eq:split}
L_0=\max\{L,\lceil10\sigma N\rceil\},\quad z=v-2L_0 .
\end{equation}
We split the cells at depth $z$ only when $z>a$.

\medskip
\noindent\textit{The direct estimate when $z\le a$.}
Since $v-a>100q$, the maximum in \eqref{eq:split} equals $L$.
Choose a test of length $L$ anchored at $p>a$, and let $[a_1,h_1]$ be an
originating interval in the base. Then
$$
a_1\le p-L,\quad p+L\le h_1\le v+\sigma N,\quad v-a\le 2L .
$$
For $g=\max\{a,p-L\}$ the same origin supplies the parallel test $[g,p]$, and
$g\le a+\sigma N$ since $p-L\le v+\sigma N-2L$.
Moreover
$$
L\le v-p+\sigma N,\quad p-a\le v-p+2\sigma N,\quad
v-p\ge (v-a)/2-\sigma N>10\sigma N .
$$
Lemma~\ref{le:graph} gives the third estimate with a possibly positive cost,
$c=k(a,p)$. Removing the factors reached at $p$ leaves $\hc_i^B(p,v)$.

\medskip
\noindent\textit{The near contribution when $z>a$.}
Split both transforms at depth $z$ and expand the two squares. Keep all the old
factors in this expansion. A term is near if both displacements of the cell centres
within the corresponding squares have length at most $10(d+1)2^{-z}$.
Each cell then has a bounded number of possible partners. Applying the square
inequality in the graph proof and counting labels gives the factor
$$
2^{2u(z-a)}R^{-4I(a,z)}R^{2I(a,z)+O_d(\sigma)}
=R^{-2(A_z-A_a)+O_d(\sigma)}.
$$
Only in the resulting positive integral do we delete factors reached at $z$.
This gives $\hc_i^B(z,v)$ with $c=0$.

\medskip
\noindent\textit{The far contribution when $z>a$.}
We follow the stationary phase argument of~\cite[pp.~51--53]{OAI}.
Fix a spatial quadruple and write $d_1=|x-x'|$, $d_2=|y-y'|$,
$d_+=\max\{d_1,d_2\}$ and $d_-=\min\{d_1,d_2\}$.
In a far term $d_+\gtrsim_d 2^{-z}$. On the radial support the larger angular
integral has parameter $\Lambda=rd_+\gtrsim_d 2^{2L_0}$, and
$$
D_*^2/\Lambda\lesssim_d
\max\{R^{2\sigma}2^{-2L_0},R^{-98\sigma}2^{2(L-L_0)}\}
\le R^{-18\sigma}.
$$
By the direct spherical expansion~\cite[Lemma~7.5, (7.14)]{OAI}, the two phases are
$\pm rd_+$ and the leading factor is $(rd_+)^{-(d-1)/2}$. After extracting that
factor, the coefficients and any fixed number of their derivatives in $r/2^v$
are bounded. A coefficient of order $j$ has at most $2j$ angular derivatives
compensated by $\Lambda^{-j}$. At order $J'$ the relative remainder is
$O_{J'}(\Lambda^{-J'}D_*^{2J'+d+2})$, which is smaller than any prescribed power
$R^{-T'}$ on choosing $J'$ sufficiently large.

If $d_+>2d_-$, leave the other angular integral unexpanded. The derivative of the
combined phase in $r/2^v$ has absolute value at least $2^v(d_+-d_-)>2^{v-1}d_+$.
Integration by parts gives an arbitrary power saving. Otherwise apply the same
expansion to the other angular integral. For $2^{-n-1}<d_+\le2^{-n}$ choose
$a'=n+\log_2 K_d$. Then both lengths lie between $K_d2^{-a'}/4$ and $K_d2^{-a'}$.
Passing to depth-$a'$ cell centres changes them by at most $2\sqrt d\,2^{-a'}$,
so the cell pairs satisfy \eqref{eq:sep}. Since $d_+\le\sqrt d\,2^{-a}$ and
$d_+\gtrsim_d2^{-z}$, we have $a<a'\le z+O_d(1)<v$.
Two integrations by parts in the scaled radial variable, together with the trivial
estimate for small phase derivative, bound the kernel by
\begin{equation}\label{eq:far}
C2^{-(d-1)(v-a')}(1+2^v|d_1-d_2|)^{-2}.
\end{equation}
The phases with equal signs satisfy $d_1+d_2\ge|d_1-d_2|$.

The stationary coefficients still impose the level-$(i+1)$ tests of $\ma(a',v)$ on
both internal pairs $(x,x')$ and $(y,y')$. To see this, $[a',v]$ lies inside the base
and the relevant anchors are strictly deeper than $a'$. All their cutoffs were retained
in the far expansion, including when $a'<z$. Each coefficient uses angular derivatives
of the two symbols at the direction of the displacement or its negative. The support
inclusion in \eqref{eq:mask} and symmetry of the tests give the assertion.

With the positive bound \eqref{eq:far} and these test restrictions in place, drop the
condition on the depth-$z$ cell labels and sum that partition, keeping the distance band.
The four splitting factors cancel the four denominators $M(z)$, leaving $M(a)^{-4}$.
Now split at depth $a'$. By \eqref{eq:centres} there are at most
$R^{2I(a,a')+O_d(\sigma)}$ choices of the first cells of the two internal pairs,
each with boundedly many partners by \eqref{eq:sep}. For a fixed quadruple of cells
apply \eqref{eq:binmix} to the two internal distance measures at width $2^{-v}$.
The bin sums are bounded by \eqref{eq:collision}, so the integral of the last factor
in \eqref{eq:far} costs at most
$CM(a')^4 2^{-\theta(v-a')}\max\dc_{i+1}(a',v)$.
Since $d-1+\theta=2u$, the remaining factors combine as
\begin{equation}\label{eq:farbalance}
\begin{aligned}
&2^{2u(v-a)} 2^{-(d-1)(v-a')} 2^{-\theta(v-a')}
\frac{M(a')^4}{M(a)^4} R^{2I(a,a')}\\
&\quad=2^{2u(a'-a)}R^{-2I(a,a')}=R^{-2(A_{a'}-A_a)} .
\end{aligned}
\end{equation}
This is \eqref{eq:transition} with $c=0$ for each far depth $a'$.

\subsection{Summing the costs}

\begin{proof}[Proof of Proposition~\ref{pr:angular}]
We use the two-depth minimum of~\cite[Section~10]{OAI}. For a current interval
$I=[a,h]$ of width at least $10q$ define
$$
\mathcal V(I)=\min\{A_j+A_l:a\le j<l\le h,\ l-j\ge10q\}.
$$
For an angular quantity we take the current interval $[a,v]$ in this definition.
The base determines which tests are available, but it need not be the current interval.

\medskip
\noindent\textit{Change of the minimum.}
Each step of positive cost leads to an interval $I'$ of width greater than $10q$.
For the suffix step this follows from $2p>a+h$, and in the two graph steps
$v-p$ is at least half the old width minus $\sigma N$. We show that
\begin{equation}\label{eq:pay}
c\le\mathcal V(I')-\mathcal V(I)
\end{equation}
whenever the two minima are defined. For zero costs this follows from nesting.
In the remaining cases start with an arbitrary admissible pair $(j,l)$ in $I'$.

\begin{enumerate}
\item For a suffix step $I'=[a,p]$. Since $a+10q\le l\le p$, the index $l$ lies
in the eligible blocks for the parent, so $A_l\ge A_p$. Replace $l$ by a minimizer
on $[p,h]$. This preserves separation and decreases the sum by at least $\ell(p,h)$.
\item In a high-frequency step $I'=[p,v]$. Now $p\le j\le v-10q\le h-10q$
lies in the eligible blocks. Replacing $j$ by a minimizer on $[a,p]$ decreases
the sum by at least $k(a,p)$.
\item In a direct step let $L'$ be the maximal remaining length and $[a_1,h_1]$
the chosen origin. Let $i_0$ minimize $A$ on $[a,p]$. If $k(a,p)>0$, then
$A_{i_0}<A_p$. Since $i_0\le p$, this places $i_0$ to the left of the eligible
blocks of the origin. Consequently
$$
a\le i_0<a_1+2q,\quad v\le a+2L'<a_1+2q+2L'\le h_1+2q .
$$
Thus $p\le j\le v-10q<h_1-8q$ lies in the eligible blocks of the origin.
In the actual parent $[a,v]$ we may replace $j$ by $i_0$, decreasing the sum
by at least $k(a,p)$.
\end{enumerate}
Minimizing over $(j,l)$ proves \eqref{eq:pay}.

\medskip
\noindent\textit{Number of reductions.}
There are at most $K=1/\kappa+2$ block representatives for large $N$.
Every direct or high-frequency step advances the left endpoint to a new representative.
A suffix step decreases the right endpoint by at least $q$, and a low-frequency step by
at least $\sigma N$. Each far step ends a run of angular integrals, and such a run begins
only at the root or immediately after a high-frequency step. Thus there are at most $K+1$
far steps.

After a near step with a nonterminal child, the new width is twice the previous largest
length. Indeed the lower cutoff in \eqref{eq:split} cannot give a nonterminal width.
If the largest remaining length decreases, a previously maximal anchor has been reached.
Each such anchor is passed at most once. If the length is unchanged, the next step is
direct. Counting also a possible terminal near step gives at most $2K+1$ near steps.
In total there are at most $20/\kappa$ steps other than low-frequency steps and at
most $1/\sigma$ low-frequency steps. Only suffix, low-frequency and far steps increase
the index, by one each. Even the extra support level $i+1$ is therefore available
before the maximum $J$ is reached.

\medskip
\noindent\textit{The exponent along a branch.}
Let $a_f$ be the last left endpoint and $I_*$ the last interval on which the minimum
is defined. The profile differences in \eqref{eq:transition} telescope to $-2A_{a_f}$.
If the final interval has width less than $10q$, the step reaching it had cost zero.
Hence the sum of costs is at most $\mathcal V(I_*)-\mathcal V([0,v])$, where $v$
is the initial frequency depth. The interval $I_*$ contains $a_f$ and has width
at least $10q$. It contains two depths separated by $10q$ and both within $10q$ of
$a_f$. By \eqref{eq:profileprop},
$$
\mathcal V(I_*)\le2A_{a_f}+20d q/N,\quad
\mathcal V([0,v])\ge -O_d(\sigma).
$$
The terminal estimate and the multipliers along this branch therefore cost at most
$R^{O_d(\kappa+\sigma/\kappa)+o(1)}$. The same bound holds for a branch ending
at the lowest frequencies in \eqref{eq:prefix}. Only the $20/\kappa$ steps outside
the low-frequency row incur fixed $O_d(\sigma)$ losses. Polynomially many choices
at each of boundedly many steps contribute $R^{o(1)}$.

Finally all individual exponents are bounded by a dimensional constant, by
\eqref{eq:profileprop}. Choose $T$ greater than that bound times
$20/\kappa+1/\sigma+2$, with an extra fixed margin. Then the accumulated additive
errors are negligible. To make this choice uniform, first fix the inverse expansion
order in Lemma~\ref{le:conversion}. Each such conversion begins with undifferentiated
cutoffs. Take the larger of the resulting derivative bound and the initial one.
Direct and near steps only restrict symbols and delete reached factors. The far
expansion leads to a distance count and carries no derivatives into the next step.
Thus the direct expansion orders and the numbers of integrations by parts can be
chosen last, independently of $N$. This proves \eqref{eq:mainangular}.
\end{proof}

\section{A fixed measure on the distance set}\label{sec:finish}

\subsection{Retaining pairs at every sufficiently fine scale}

For each $N$, use the regular classes and cutoffs fixed in Section~\ref{sec:tests}.
For $0\le L\le N$ and a retained class $C$, define
$$
m_{C,L}(x,w)=\prod_{\mathfrak t\in\ma_C(0,L)}w_{0,\mathfrak t}(x,w).
$$
The subscript $C$ specifies the class used to select the list. For a retained pair
$x\in C$, $y\in C'$ set
$$
\Theta_{N,L}(x,y)=m_{C,L}(x,e(x,y))m_{C',L}(y,e(x,y)),
$$
and set $\Theta_{N,L}=0$ if either point belongs to a discarded class. Define
\begin{equation}\label{eq:tau}
\tau_{N,L}=D_\#\left(D^{-(d-1)/2}\Theta_{N,L}\,(\mu\otimes\nu)\right).
\end{equation}
Separation bounds the masses of these positive measures uniformly.
Since the classes are fixed for the whole range of $L$ and the lists are nested,
$$
0\le\tau_{N,L}\le\tau_{N,L'}\quad(0\le L'\le L\le N).
$$

For this $N$, remove from $\Gamma$ the discarded pairs and all pairs failing any
level-zero test in either list at $L=N$. To bound the loss at the first endpoint,
fix a class $C$ and $x\in C$ in its occupied cubes. By Lemmas~\ref{le:geom}
and~\ref{le:exception} each test costs at most $R^{-\sigma}$ for the direction
image of $\nu|_{\Gamma_x}$. The number of tests is polynomial in $N$.
Integration over $x\in C$ contributes the factor $\mu(C)$.
The opposite class does not enter this test, so we need no division by its mass.
Sum over $C$ and repeat with the two laws interchanged. Including the discarded
classes, the total mass removed is $R^{-\sigma+o(1)}$. We may also remove the
null sets of points in unoccupied cubes.

The sum of these losses over $N\ge N_0$ is less than half the mass of $\Gamma$
for sufficiently large $N_0$. Take a compact subset $K$ of positive product measure
in the common remainder. By \eqref{eq:mask} every required cutoff equals one on
these pairs. Consequently the measure introduced in Section~\ref{sec:geom} satisfies
\begin{equation}\label{eq:fixed}
0\ne\lambda_K=D_\#\left(D^{-(d-1)/2}\ind_K\,(\mu\otimes\nu)\right)
\le\tau_{N,L}\quad(N\ge N_0,\ 0\le L\le N).
\end{equation}
The compactness of $K$ gives $\supp\lambda_K\subset D(K)\subset D(\pairs)$.
The classes at different finest depths need not be nested.

\subsection{A block of frequency shells}

Let $v>100q$ and $v\le L\le\min\{N,v+\sigma N\}$. We show that
\begin{equation}\label{eq:shell}
\int_{2^{v-1}\le |r|\le 2^{v+1}}|\hf\tau_{N,L}(r)|^2\,dr
\le 2^{bv}R^{O_d(\kappa+\sigma/\kappa)+o(1)}.
\end{equation}
Start with a single pair of classes in \eqref{eq:tau}, using their normalized laws.
Both root model masses equal one. The two supports are separated, $v\ge20\sigma N$
and the largest test length is at most $L/2\le v/2+\sigma N$.
Thus \eqref{eq:convert} applies with $a=0$.

The two angular integrals in \eqref{eq:angular} may involve different profiles.
Denote their values at radius $r$ by $E_1(r),E_2(r)$. By Cauchy--Schwarz,
$$
2^{2uv}\int E_1 E_2\,d\lambda_v
\le\prod_{j=1}^2\left(2^{2uv}\int E_j^2\,d\lambda_v\right)^{1/2}.
$$
Each parenthesis uses two copies of one class in a single root cube. The list is
exactly $\ma_C(0,L)$ for that class, since all anchors are positive. The base is
$[0,L]$, the current interval is $[0,v]$, and the symbols have the fixed bounds
from Lemma~\ref{le:conversion}. Proposition~\ref{pr:angular} controls both terms.
Undoing the factor $2^{-bv}$ in \eqref{eq:convert} gives \eqref{eq:shell}
for the normalized class pair. The weights $\mu(C)\nu(C')$ sum to at most one,
so convexity gives the same estimate after restoring all classes. The measure
is positive, hence its Fourier transform has symmetric modulus.

\subsection{Comparison of the low frequencies}

Domination of positive measures need not give monotonicity of the integral on
a single shell. For a finite positive measure $\rho$ on $\R$ use instead
$$
\calE_L(\rho)=\int_\R(1-2^{-L}|r|)_+|\hf\rho(r)|^2\,dr .
$$
By Fubini and direct integration,
$$
\calE_L(\rho)=
2^L\iint\sinc^2(2^{L-1}(x-y))\,d\rho(x)\,d\rho(y).
$$
Thus $\calE_L(\rho)\le\calE_L(\rho')$ whenever $0\le\rho\le\rho'$.

Starting at $L_0=101q<N$, increase the depth by $\lfloor\sigma N\rfloor$ at each
step until $N$ is reached, shortening the last step if necessary.
For consecutive depths $L'<L$, the weight at depth $L'$ is at least $1/2$
on $|r|\le2^{L'-1}$. The remaining frequencies up to $2^L$ are covered by
the shells $L'\le v\le L$. For every one of them, $v>100q$ and
$0\le L-v\le\sigma N$. We may therefore use \eqref{eq:shell} for the same
measure $\tau_{N,L}$ throughout this block. It follows that
$$
\begin{aligned}
\calE_L(\tau_{N,L})
&\le 2\calE_{L'}(\tau_{N,L})
 +(N+1)2^{bL}R^{O_d(\kappa+\sigma/\kappa)+o(1)}\\
&\le 2\calE_{L'}(\tau_{N,L'})
 +(N+1)2^{bL}R^{O_d(\kappa+\sigma/\kappa)+o(1)} .
\end{aligned}
$$
At depth $L_0$ the mass bound gives $O(2^{101q})$. There are at most $2/\sigma+1$
steps for large $N$, so the accumulated factors of two are independent of $N$.
Using \eqref{eq:fixed} and positivity of the kernel once more, we obtain
\begin{equation}\label{eq:last}
\int_{|r|\le2^{N-1}}|\hf{\lambda_K}(r)|^2\,dr
\le 2\calE_N(\lambda_K)\le 2\calE_N(\tau_{N,N})
\le R^{b+O_d(\kappa+\sigma/\kappa)+o(1)}.
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
Fix $0<\epsilon<1-b-t$ using \eqref{eq:slope}. First choose $\kappa$ sufficiently
small and then $\sigma$ sufficiently small that the fixed exponent loss in
\eqref{eq:last} is less than $\epsilon/2$. For these choices, \eqref{eq:objective}
holds for all sufficiently large $N$ with the same $K$. Applying it at depth $N+1$
gives
$$
\int_{2^{N-1}\le |r|\le 2^N}|\hf{\lambda_K}(r)|^2 |r|^{t-1}\,dr
\lesssim 2^{(b+\epsilon+t-1)N}.
$$
The series converges. Near zero we use $t>0$ and finiteness of $\lambda_K$.
By the Fourier identity for Riesz energy~\cite{Fourier}, $I_t(\lambda_K)<\infty$.
Hence $\hdim D(\pairs)\ge t$. Undoing the common similarity preserves dimension.
As $t$ was arbitrary in \eqref{eq:goal}, this proves \eqref{eq:pair}.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}